\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hmargin=1in,vmargin=0.92in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Computational lemma}
\newcommand{\cR}{K^{\mathrm{lin}}}
\newcommand{\cP}{K^{\mathrm{ps}}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\title{Straight lines and pseudolines give different\protect\\ maxima for planar ten-sets}
\author{}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A ten-set of a finite planar point set is a ten-element subset that a line
strictly separates from the remaining points. We give a computer-assisted
proof that 35 points have at most 110 ten-sets and exhibit integer
coordinates attaining 110. In the generalized point configuration model
the maximum is 111. This gives a counterexample to the equality suggested
by the computational evidence reported by Gaetz et al. A reduced reversal
word on 35 labels gives the lower
bound. For the upper bounds we convert a circular sweep into a periodic
path of sets ordered by the angular order of the labels. An integer
potential on a finite directed graph restricts equality to 24 cyclic
patterns. Each pattern forces determinant inequalities on nine of the
original sites whose product is a strict inequality between equal
monomials. The supplement contains the constructions, graph enumeration
and finite exclusion certificates. The same circular sweep gives another
proof of Pel\'aez Vald\'es's upper bound of $\lfloor 11n/6\rfloor$ for
the number of planar three-sets when $n\ge8$.
\end{abstract}

\section{The two maxima}
For a set $P$ of $n$ points in the plane, a $k$-set is a subset $A$
of size $k$ such that some affine linear functional is strictly larger on
every point of $A$ than on every point of $P\setminus A$. Write
$\cR_k(n)$ for the largest number of distinct $k$-sets. A small
perturbation preserves all strict separations, so general position and
distinct directions for all pairwise differences may be assumed in proving
an upper bound.

The generalized model uses simple allowable sequences. A half-period
starts in some permutation of the labels, makes $\binom n2$ adjacent
swaps, and ends at the reverse permutation. Each unordered pair swaps
once. A full period continues through the reverses of the half-period
permutations. The generalized $k$-sets are the distinct prefixes of
size $k$ in the full period. Equivalently one collects both the prefixes
and suffixes of size $k$ in a half-period. We denote their largest possible
number by $\cP_k(n)$. A rotating direction on an ordinary point set
gives such an allowable sequence.

\begin{theorem}\label{thm}
The full-direction maxima on 35 labels satisfy
\[
          \cR_{10}(35)=110,\qquad \cP_{10}(35)=111.
\]
\end{theorem}

Gaetz, Gao, Jiradilok, Nenashev and Postnikov record in
\cite[Sec.~1.1]{gaetz} that the data then available supported equality
between these maxima. They also distinguish the full-direction count
from the maximum multiplicity of one generator in a reduced reversal
word. The two statistics use different sets of crossing events. Our
proof uses a graph for one level of a linear sweep to control the
full-direction count. The distinction matters because a single wiring
diagram that cannot be straightened can share its count with some other
straight arrangement. The upper bound in Theorem~\ref{thm} excludes all
straight configurations with 111 ten-sets.

\section{Two explicit lower bounds}
Write $[i j h]=\det(P_j-P_i,P_h-P_i)$. Orient a chord from $P_i$ to
$P_j$ and count the other points strictly to its right. An oriented chord
with $k-1$ points to its right corresponds to one change of the $k$
largest projections during a full turn. Each strict $k$-set appears in
a connected open arc of directions: the inequalities defining its
directions are strict homogeneous linear inequalities in the normal.
Thus counting the boundary events counts the sets. For the 35 integer
pairs in \file{full10_straight35.json}, all $\binom{35}{3}$ determinants
are nonzero, and 110 oriented chords have nine points on their right.
This establishes $\cR_{10}(35)\ge110$ by integer arithmetic.

For the generalized lower bound, \file{explicit_wiring/ten_sets_wiring35.json} gives
a word of length 595 on adjacent transpositions. Starting in its given
order, each step exchanges an increasing pair, and the word ends at the
reverse of the starting order. There are $\binom{35}{2}=595$ distinct
pairs, so the word is reduced. Its transpositions at positions 10 and 25
occur 55 and 56 times respectively (positions start at one). Collecting
the first and last ten labels after each step, including the initial
state, gives exactly 111 distinct ten-subsets. This last check avoids
any assumption about duplicate sets at opposite ends of the sweep.
It proves $\cP_{10}(35)\ge111$.

\section{Unwrapping a circular sweep}
A sequence of $k$-subsets of a linearly ordered set has the
\emph{ordered separation property} if for any earlier state $A$ and
later state $B$, every label of $A\setminus B$ precedes every label of
$B\setminus A$. We require consecutive distinct states to differ by one
exchange. Finite sequences of this kind beginning with the first $k$
labels are precisely the level paths from reduced wirings, in the sense
of \cite[Prop.~2.3]{gaetz}.

\begin{lemma}\label{lift}
Let $k\ge2$ and $n\ge3k-1$. For any simple allowable sequence on $n$
labels, there is a cyclic ordering of the labels and a lift of its
full sequence of top-$k$ changes to integer labels with the following
properties.
\begin{enumerate}
\item the lifted path has the ordered separation property;
\item after each full turn, every label increases by $n$;
\item reducing labels modulo $n$ recovers the original states.
\end{enumerate}
For 35 ordinary points and $k=10$, the cyclic order can be chosen to
be the angular order about a point $O$ for which the tenth largest
projection of $P-O$ is positive in every direction.
\end{lemma}

\begin{proof}
Use the projective model of a generalized configuration
\cite[Thm.~4.4]{goodman}, recalled in \cite[Thms.~24--25]{cardinal}.
Cut the projective plane along its distinguished pseudoline at infinity
to obtain a disk with antipodal boundary points identified.
Sample each open interval of constant permutation and subdivide so
successive sample angles are less than $\pi$ apart. Choose distinct
projective sample points, including between the two opposite halves.
The pencil of pseudolines from each sample point to the sites orders the
sites by that permutation. These pencils can all be taken in the same
enlargement of the arrangement, as in the proof of
\cite[Thm.~25]{cardinal}. In each pencil consider the member through
the $k$th site, counting from the top. Its closed inner side contains
$n-k+1$ sites, and only the $k$th site lies on its boundary. Any three
such sides share at least $n-3(k-1)\ge2$ sites. Their boundaries have
only three site incidences in total, so some shared site lies on at
most one boundary. A small move into that side, if needed, gives a
point in all three open sides.

Every nonempty finite intersection of open inner sides is an open disk,
being a cell of the subarrangement formed by their boundaries and the
line at infinity. The planar topological Helly theorem gives a point
$O$ in all the open inner sides. Choose it off the existing pseudolines.
In each pencil add its member through $O$. Between the $k$th member
and the nearer of the $(k+1)$st member and the member through $O$, choose
a point in the open strip. Levi's enlargement lemma joins it to the
ideal point by a separator. Members of a pencil meet at infinity, so
they cannot cross in the affine part. The separator therefore has
exactly the top $k$ sites on its outer side and $O$ on its inner side.

For 35 ordinary points and $k=10$, there is a choice of $O$ good for
all directions simultaneously. The convex hulls of all 26-point
subsets have interiors intersecting in every triple, since the three
subsets share at least eight points. Ordinary Helly gives a common
interior point, which ensures that every halfplane through $O$ has at
least ten sites in its open side. The strict inequalities permit $O$
to avoid every line through a pair of sites. In this case choose $O$ first,
then choose each sampled separating threshold below the tenth score and
above both zero and the eleventh score, using projections relative
to $O$.

Add the pseudolines joining $O$ to the sites and, as required, to the
ideal directions and to pairwise separator intersections. Reuse a
line already present for a prescribed pair. The rays from $O$ towards
the sites have distinct directions, since $O$ avoids every pair line.
Their cyclic order agrees with that of their ideal endpoints: the
arcs from $O$ to the boundary are disjoint away from $O$. Parametrize
the ideal circle with antipodes at distance $\pi$. The outer side of a
separator has an open interval $(a,a+\pi)$ of ideal directions; its
start advances in sweep order. Any selected site lies on a ray from
$O$ with endpoint in that interval. Indeed, the ray crosses the
separator once when its endpoint is in the interval, and never crosses
when the endpoint is on the inner side or at a parallel direction.
Choose the unique lifted direction of each selected ray in this open
interval, and label the lifted site rays consecutively by integers.

Consider separators with lifted starts $a<b<a+\pi$. In the common
angular wedge $(b,a+\pi)$ each site ray meets both separators. Near the
first boundary ray it meets the first separator first: the second
separator goes to infinity at $b$, whereas the first crosses that
boundary ray at a finite point. Near the other boundary their order is
reversed. The two separator arcs cross once in this wedge. To see the
ordering on any intermediate site ray, cut the wedge by the ray through
their crossing. Before this ray, a reversed order would force a second
intersection, by the alternating order of the endpoints of the two
separator arcs in the subdisk. After it, the reverse order holds.
On the crossing ray a site beyond one separator is beyond both.
Consequently all first-only selected sites in the overlap precede all
second-only sites. Directions outside the overlap already have this
order. When $b\ge a+\pi$ the lifted selection intervals are disjoint
and ordered. This proves ordered separation for any pair of lifted
states. For consecutive samples, common sites receive the same lift
because the intervals overlap in the same lifts. Repeated consecutive
states can be dropped. A turn advances all site directions by $2\pi$
and all integer labels by $n$.
\end{proof}

\section{The graph on successive label cuts}
Here is the transfer used in the computation. Fix $k=10$ and consider
first a finite path from the first ten labels to the last ten. An event
exchanges a smaller label for a larger one. At an interior label cut
after $j$, put $L(t)=A(t)\cap\{i:i\le j\}$, where $A(t)$ is the active
set in chronological order. An event whose endpoints straddle the cut
removes one from $\abs{L(t)}$. Consequently there are exactly ten such
events, hence eleven time gaps $I_0,\ldots,I_{10}$. The state is an
upper triangular Boolean matrix
\[
 G_{uv}=1\quad\Longleftrightarrow\quad
 \exists\,s\in I_u,\ t\in I_v:\ s<t,\quad L(t)\setminus L(s)\ne\varnothing.
\]
Thus $G_{uu}=1$ precisely when a change internal to the left side occurs
in $I_u$. In the initial and terminal segments the same definition uses
the actual number of straddling events.

When label $j+1$ is processed, write $w(t)$ for its active status,
initially and finally zero at an interior step. The action specifies
which old straddling events end at this label (changing $w$ from 0 to
1), and in which old gaps it departs for a future label (changing $w$
from 1 to 0). There can be at most one departure per old gap. An old
gap containing an internal left change cannot contain a new departure:
taking times on opposite sides of both changes gives an earlier-only
$j+1$ and a later-only smaller label. The latter exists because the old
left set has constant size and strictly increasing sum across internal
changes in that gap. Enumerate all consistent choices of the two
bitmasks with these rules.

A departure splits an old gap into two cells of constant old left set.
On every resulting fine cell $C$, let $i(C)$ be its old gap and $w(C)$
its new-label status. Discard exactly the actions for which an ordered
pair of cells $C,D$ has $w(C)=1$, $w(D)=0$ and $G_{i(C)i(D)}=1$.
This tests every new violation of ordered separation: the only new
earlier-only label that can be too large is $j+1$. Old gain bits
remain valid on individual fine cells because a split old gap contained
no internal change. Retain old boundaries that continue to a future
label, introduce the new departures, and call the new gaps $I'_p$.
Their exact gain bits are
\[
 G'_{pq}=\bigvee_{\substack{C\subset I'_p,\ D\subset I'_q\\ C\preceq D}}
 \bigl(G_{i(C)i(D)}\ \lor\ (w(C)=0\text{ and }w(D)=1)\bigr).
\]
The reward $e$ is the number of events that end at the new label.
Starting with the empty history, the first ten labels have initial
status one and final status zero. After those ten steps, close the
reachable graph under interior steps. The rules record the originating
label of each crossing implicitly: to recover it, keep the ordered
pending-event list, close the specified slots, and insert each new
departure in its specified empty gap.

\begin{lemma}\label{walk}
The path in Lemma~\ref{lift} gives a closed walk of 35 steps in this
reachable interior graph. Its reward is the number of changes in the
full turn.
\end{lemma}
\begin{proof}
At any label cut the number of active labels to its left decreases
from ten to zero. Thus its ten crossing events define the same
matrices and actions as above. Translating the cut by 35 shifts the
time sequence by a turn, preserving the matrix, action and reward.
Each exchange is counted once, at its later physical label.

For reachability, take a finite segment of the lifted sequence extending
many turns on either side of the 36 cuts under consideration. Prepend
ten new smaller labels and replace them with the first state's labels
in increasing order. Each intermediate state retains a prefix of that
first state, preserving ordered separation with every later state.
At the other end replace the last state's labels in increasing order
with new larger labels. This gives a complete finite path. At each
central cut all ten crossing events lie in the retained time interval.
The middle time gaps and their gain bits coincide with those of the
periodic sequence. The final gap has no left label. A sufficiently
early state in the initial gap has all its labels smaller than the
labels in every bounded middle gap, so every bit $G_{0v}$ for $v<10$
is one, including $G_{00}$ because there are internal changes there.
Taking sufficiently many periods therefore preserves the central
matrices and actions, proving reachability.
\end{proof}

\section{The finite extremal computation}
\begin{claim}\label{graph}
On the reachable interior graph there is an integer function $H$
such that for every labelled transition $u\to v$ of reward $e$,
\[
                   H(u)-H(v)-35e+111\ \ge\ 0.
\]
The tight transitions lying on directed cycles have 60 states and 70
labelled arcs. They share an anchor in the sense that deleting this
one state leaves an acyclic tight graph. There are exactly 24 distinct
35-step returns to the anchor.
\end{claim}

\begin{proof}[Certificate]
\file{verify_graph.cpp} enumerates states from the ten initial
insertions and tests the displayed inequality on every outgoing
action using the integer values in \file{potential.u16le.gz}.
It topologically sorts the tight graph after deleting the anchor and
recovers the tight arcs on cycles by reachability in both directions
from the anchor. It retains the two action masks on each tight transition, including
parallel transitions with the same endpoints. The output is compared with the
labelled graph used in the 35-step enumeration. The principal counts
are given below.
\begin{center}
\begin{tabular}{lr}
\toprule
Reachable states & 4,204,379\\
Labelled transitions & 549,120,915\\
Distinct ordered pairs of endpoint states & 388,682,787\\
Tight ordered pairs of endpoint states & 6,584,727\\
States / labelled arcs on tight cycles & 60 / 70\\
\bottomrule
\end{tabular}
\end{center}
Finally, start at the anchor, follow every action to depth 35 and keep
each walk ending at the anchor. The 24 words obtained this way are
compared, including both masks of every action, with the 24 supplied
cases. Every tight closed walk of length 35 can be rotated to begin
at the anchor, by the acyclicity check.
\end{proof}

Summing the potential inequality around the walk in Lemma~\ref{walk}
gives $35\sum e\le35\cdot111$. A circular state sequence has at most
as many distinct ten-sets as changes, since each state follows an event.
Together with the wiring example, this proves $\cP_{10}(35)=111$.
If an ordinary configuration has 111 ten-sets, its walk must also have
exactly 111 changes. Every transition of this walk has zero slack,
so it must realize one of the 24 words.

\section{The determinant exclusion}
For ordinary sites use the point $O$ of Lemma~\ref{lift} as origin.
At an exchange $i\to j$ the two tied sites have the same positive
projection at the supporting direction. They are in one open semicircle,
and their lifted angular order takes $i$ to $j$ through an angle strictly
between zero and $\pi$. Hence $[i j O]>0$. The nine other active sites
are on the exterior side of the chord, the side opposite $O$. If $B$
denotes this nine-set, the signs forced on the original coordinates are
\begin{equation}\label{brackets}
  \operatorname{sgn}[i j z]=
       \begin{cases}-1,& z\in B,\\ +1,& z\notin B\cup\{i,j\}.
       \end{cases}
\end{equation}
All signs refer to actual sites on 35 labels, reduced modulo the period.

\begin{claim}\label{exclude}
Each of the 24 tight words of Lemma~\ref{graph} is inconsistent with
the signs of a real point configuration.
\end{claim}
\begin{proof}[Certificate]
Repeat the word through eight periods starting with ten anonymous
pending events. Close and insert event records according to the two
action masks. Replaying the resulting chronology determines the active
internal labels at each exchange whose endpoints have become known.
The two middle periods give identical chord records up to translation.
In one period all 111 records are accounted for, each with nine known
distinct carried labels modulo 35. Since the level is ten, this
completely determines $B$ at each recorded exchange. Substitution
in~\eqref{brackets} gives the initial bracket signs.

For each site $o$, the initial signs give a reference site $r$ for
which $[orz]$ is known for every remaining $z$. Put
$\epsilon_z=\operatorname{sgn}[orz]$. The vectors
$\epsilon_z(P_z-P_o)$ all lie in the same open halfplane bounded by
the line $or$. Their angular order is linear, and
$\epsilon_x\epsilon_y\operatorname{sgn}[oxy]$ gives its pairwise
comparisons. Transitive closure gives more signed triples. Repeating
this operation at all sites until no new sign is forced yields 6,456
of the 6,545 triple signs for each word.

Use the exact Grassmann--Pl\"ucker relation
\[
 [uvw][uxy]-[uvx][uwy]+[uvy][uwx]=0.
\]
When all three displayed terms are nonzero, the one with unique
sign is larger in absolute value than either of the other two.
For each word the certificate selects nine actual sites and 18 strict
comparisons of this type. For instance, the first word uses sites
$8,10,11,12,13,14,18,22,0$ in the zero-based cyclic numbering.
For each indicated comparison the verifier computes the signs of
all three terms, identifies the unique sign, and compares the
specified two terms in absolute value. Multiplying these strict
inequalities with the supplied positive integer multiplicities cancels
all powers of all absolute brackets. The result is $1>1$.
This is a biquadratic final polynomial in the sense of
Bokowski and Richter \cite{bokowski}. The verifier checks cancellation
separately on every one of the 24 words.
\end{proof}

Lemma~\ref{exclude} gives $\cR_{10}(35)\le110$. The integer
point set provides equality and completes the proof of
Theorem~\ref{thm}.

\section{An application to extreme triples}
An extreme triple is a three-set. Ramos \cite{ramos} bounded their
number by $\lfloor 11n/6\rfloor+1$ for $n\ge10$ and proposed removing
the extra one. Pel\'aez Vald\'es proved the sharp bound by counting allowable
sequence transpositions by convex layer, and gave matching planar
constructions \cite[Secs.~5.5.4 and~5.6.1]{pelaez}. The circular lift
gives a different derivation of the upper bound.

\begin{corollary}[Pel\'aez Vald\'es]\label{triples}
For every $n\ge8$, the full-direction maxima for extreme triples satisfy
\[
             \cR_3(n)=\cP_3(n)=\left\lfloor\frac{11n}{6}\right\rfloor .
\]
\end{corollary}
\begin{proof}
Let $h$ be the number of changes of the top three labels in one full
turn of a simple allowable sequence. Since $n\ge 3\cdot3-1$,
Lemma~\ref{lift} gives a path of triples whose last state is its first
state shifted by $n$. Any number of translated copies concatenate
with ordered separation. This is a repeatable pattern of length $h$
and shift $n$ in the sense of Gaetz et al.\ \cite[Def.~3.5]{gaetz}.
Repeating the pattern $t$ times gives $th$ exchanges on $tn+O(1)$
labels. Thus $h/n\le c_3$, where $c_3$ is the limiting maximum
number of position-three swaps per label in a reduced reversal word.
Gaetz et al.\ prove $c_3=11/6$ \cite[Sec.~3.2 and Thm.~1.1]{gaetz}.
Each distinct triple visited in the full turn follows a change, so
$\cP_3(n)\le\lfloor 11n/6\rfloor$.

Pel\'aez Vald\'es's planar lower bound
\cite[Thms.~5.5--5.6]{pelaez} and $\cR_3(n)\le\cP_3(n)$ give equality.
One can also use Ramos's construction \cite[Thm.~3.1(ii)]{ramos}
for $n\ge16$, $n\ne19$, together with the integer coordinates in
\file{small3_points.json}. For $n=8,\ldots,15$ the oriented-chord
count with two sites to the right gives $14,16,18,20,22,23,25,27$,
respectively. For $n=19$ it gives $34$.
\end{proof}

\clearpage
\section*{Code, data and computational provenance}
The \href{https://github.com/alexanderwhatley/ten-sets-on-35-points/tree/21668a222a30baf76d1390732137f168b01a4e39}{code and data},
also distributed as \file{Ten_Sets_on_Thirty_Five_Points_Code.zip}, contain
the witnesses as plain \mbox{JSON}, the
integer potential, the original transfer enumeration and potential
search programs, and a verifier. Run \verb|python3 verify.py| with
Python 3.10 or later and a C++20 compiler. It regenerates the full
graph, checks its tight cyclic arcs against the local input, and runs
both witness and determinant checks. The option \verb|--quick|
checks the witnesses and the 24 exclusions using the supplied cyclic
arcs. Global exhaustiveness is checked by the full run. No floating
point inequalities enter the certificates. The transfer definition,
circular reduction, and implication from bracket signs to the
determinant contradiction are mathematical parts of the proof.
AI assistance was used in the search for examples and obstructions,
the implementation, and the preparation of this manuscript.

\end{document}